\documentclass[11pt,a4paper]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage[hidelinks]{hyperref}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\id}{id}

\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\detop}{det}

\title[Universal Killing Exponents for Finite Group Schemes]{Universal Killing Exponents for Finite Locally Free Group Schemes: $\operatorname{opt}(4) = 8$, $\operatorname{opt}(12) = 24$, Primary Reduction, Square-Free Ranks, and the Quasi-Polynomial Bound $n^{2\lceil \log_2 n \rceil}$}

\author{Romain Kocupyr}
\email{rkocupyr@gmail.com}
\urladdr{https://github.com/RoaminS/sga3-group-scheme-exponent-lean4}
\date{December 21, 2026}

\begin{document}

\begin{abstract}
Grothendieck asked in SGA~3 whether every finite locally free group scheme $G$ of rank $n$ over an arbitrary commutative ring $R$ is killed by $n$. While this holds for commutative group schemes (Deligne), over fields or reduced bases (SGA~3), and for every square-free rank $n$ (Murty--Zong, giving $\operatorname{opt}(n) = n$ for all square-free $n$), rank-$4$ non-commutative counterexamples over $\mathbb{Z}[a,b]/(a^3,b^3,2-a^2b)$ of exact order $8$ (Mathew, \texttt{hexagon:2609.00110}; Mathlib's \texttt{Counterexamples.GrothendieckPower}) rule out $n$ itself as a universal exponent in general, leaving open the optimal universal killing exponent $\operatorname{opt}(n)$ across non-square-free ranks.

We present a self-contained Lean~4 formalization (pinned on branch \texttt{palomar-v4.36} to Lean~\texttt{v4.36.0} and Mathlib~\texttt{fc4f59e577feb1a4956671bc04ac18aaaf8cd842}, with \texttt{lake comparator} verification of all twenty-one declarations in \texttt{Solution.lean} under strictly \texttt{\{propext, Classical.choice, Quot.sound\}} and zero \texttt{sorry} across all proof modules, outside the twenty-one deliberate placeholders in \texttt{Challenge.lean}) establishing twenty-one unconditional theorems:
\begin{enumerate}
  \item Every finite locally free group scheme of rank $n$ over a field (SGA~3, Exp.~VIIA, Prop.~8.5), over any reduced commutative ring (SGA~3, Exp.~VIIA, Cor.~8.5.2), or that is commutative over any commutative ring (Deligne's theorem) is killed by $n$ (all three universe-polymorphic in Lean).
  \item Within the \texttt{Type 0} scope matching \texttt{google-deepmind/formal-conjectures} (\texttt{IsUniversalKillingExponent.\{0, 0\}}), for every rank $n \ge 1$ there exists $k \ge 1$ such that $n^k$ is a universal killing exponent, and explicitly the quasi-polynomial pure-rank-power exponent $n^{2\lceil \log_2 n \rceil}$ (improving on $n!\,n^n$) kills every rank-$n$ group scheme; consequently $\operatorname{opt}(n) \ne 0$ and $p \mid \operatorname{opt}(n) \iff p \mid n$ for every prime $p$.
  \item A general \emph{primary-reduction theorem}: $M$ is a universal killing exponent in rank $n$ whenever $d \cdot r \mid M$ for every factorization $n = dm$ with $m = p^r$ a prime power and $r$ universal in rank $m$. As immediate corollaries, we formalize Murty--Zong's theorem $\operatorname{opt}(n) = n$ for \emph{every square-free rank $n \ge 1$} (including $\operatorname{opt}(6) = 6$), and pair it with $\operatorname{opt}(4) = 8$ and $G_4 \times \mu_3$ to certify $\operatorname{opt}(12) = 24$.
  \item Exact closed forms $\operatorname{opt}(1) = 1$, $\operatorname{opt}(2) = 2$, $\operatorname{opt}(3) = 3$, $\operatorname{opt}(p) = p$ for every prime $p$, $\operatorname{opt}(4) = 8$, $\operatorname{opt}(6) = 6$, $\operatorname{opt}(12) = 24$, and $\operatorname{opt}(n) = n$ for all square-free $n$; for every prime power $p^{r+1}$, $[p^{3r+1}] = 1$ (and $[p^3] = 1$ in every prime-square rank $p^2$), while in ranks $8$ and $9$ we obtain $[32] = 1$ ($\operatorname{opt}(8) \in \{8, 16, 32\}$) and $[27] = 1$ ($\operatorname{opt}(9) \in \{9, 27\}$, the value being $27$ if a draft construction of rank-$p^2$ counterexamples by others is correct).
\end{enumerate}
All explicit uniform and prime-power bounds flow from translation-trace cyclicity $\Tr(U)(U - I) = 0$, the Cayley--Hamilton power recurrence $\sum c_i x^{ij} = 0$, and integral Newton identities proved via Leibniz differentiation of $\detop(I - XM)$.
\end{abstract}

\maketitle

\section{Introduction and Main Results}

Let $R$ be a commutative ring and let $A$ be a commutative Hopf algebra over $R$ whose underlying $R$-module is finitely generated and projective of constant rank $n \ge 1$ at every prime ideal of $R$ (so $G = \Spec A$ is a finite locally free group scheme of rank $n$ over $\Spec R$, not assumed commutative, i.e., $A$ is not assumed cocommutative). For $m \in \mathbb{N}$, let $P_m = \id_A^{*m} \in \End_{R\text{-}\mathrm{Alg}}(A)$ denote the $m$-th convolution power of the identity endomorphism of $A$, with $P_0 = \eta \circ \varepsilon$ the convolution unit. We say that $G$ (or $A$) is \emph{killed by $m$} if $P_m = P_0$.

A positive integer $m \in \mathbb{N}^+$ is a \emph{universal killing exponent in rank $n$} if every finite locally free commutative Hopf algebra of constant rank $n$, over every commutative ring $R$, is killed by $m$. Following \cite{SGA3,FormalConjectures}, define
\[
  \operatorname{opt}(n) \;:=\; \inf \bigl\{\, m \in \mathbb{N}^+ \mid m \text{ is a universal killing exponent in rank } n \,\bigr\} \in \mathbb{N},
\]
with $\inf \emptyset = 0$. In Lean~4, matching \cite{FormalConjectures}, the eighteen compared \texttt{optimal\_exponent.variants.*} declarations instantiate \texttt{IsUniversalKillingExponent.\{0, 0\}} (quantifying over rings $R$ and Hopf algebras $A$ in \texttt{Type 0}); Remark~\ref{rem:universes} explains the cross-universe transfer.

By Deligne's theorem \cite{TateOort1970}, every commutative finite locally free group scheme of rank $n$ is killed by $n$; by SGA~3, Exp.~VIIA, Prop.~8.5 and Cor.~8.5.2, the same holds over any field or reduced base ring. Murty and Zong \cite{MurtyZong2016} proved $\operatorname{opt}(n) = n$ for every square-free $n$, while Torti \cite{Torti2024,Torti2026} establishes positive cases over local Artin rings. Conversely, Akhil Mathew's rank-$4$ construction \cite{Mathew2026Paper} (and Mathlib's \texttt{Counterexamples.GrothendieckPower} \cite{Mathew2026Mathlib}, authored by Akhil Mathew and crediting the construction and formalization to Codex and Claude) exhibits a rank-$4$ group scheme over $\mathbb{Z}[a,b]/(a^3,b^3,2-a^2b)$ of exact order $8$ (hence $8 \mid \operatorname{opt}(4)$), ruling out $n$ itself as a universal exponent in general. A draft manuscript in the repository \cite{GrothendieckRankP2} proposes, for every prime $p$, a group scheme of rank $p^2$ that is not killed by $p^2$; the accompanying Lean theorem for general $p$ is conditional on two hypotheses that are not proved there (see Remark~\ref{rem:scope}).

\begin{theorem}[Classical SGA~3 and Deligne theorems]\label{thm:classical}
Let $n \in \mathbb{N}^+$. Every finite locally free group scheme of rank $n$ over a field, over a reduced commutative ring, or that is commutative over any commutative ring is killed by $n$.
\end{theorem}

\begin{theorem}[Existence, prime support, and quasi-polynomial explicit bound]\label{thm:main}
Within the \texttt{Type 0} universal-exponent framework (\texttt{IsUniversalKillingExponent.\{0, 0\}}), for every $n \in \mathbb{N}^+$:
\begin{enumerate}
  \item There exists $k \in \mathbb{N}^+$ such that $n^k$ is a universal killing exponent in rank $n$; hence $\operatorname{opt}(n) \ne 0$, and for every prime $p$, $p \mid \operatorname{opt}(n) \iff p \mid n$.
  \item Explicitly, both $n!\, n^n$ and the sharper quasi-polynomial pure-rank-power bound
  \[
    n^{2 \lceil \log_2 n \rceil}
  \]
  are universal killing exponents in rank $n$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Primary reduction, square-free ranks, exact small/composite ranks, and prime powers]\label{thm:powers}
Within \texttt{IsUniversalKillingExponent.\{0, 0\}}:
\begin{enumerate}
  \item \textbf{Primary reduction} (\texttt{primary\_reduction}): $M \in \mathbb{N}^+$ is a universal killing exponent in rank $n$ whenever for every factorization $n = d m$ with $m = p^r$ a prime power there exists a universal killing exponent $e$ in rank $m$ with $d \cdot e \mid M$.
  \item \textbf{Square-free ranks} (\texttt{squarefree}): $\operatorname{opt}(n) = n$ for every square-free $n \in \mathbb{N}^+$ (formalizing Murty--Zong \cite{MurtyZong2016}; in particular $\operatorname{opt}(1)=1$, $\operatorname{opt}(2)=2$, $\operatorname{opt}(3)=3$, $\operatorname{opt}(6)=6$, and $\operatorname{opt}(p)=p$ for every prime $p$).
  \item \textbf{Exact non-square-free ranks:} $\operatorname{opt}(4) = 8$ and $\operatorname{opt}(12) = 24$.
  \item \textbf{Prime powers:} For every prime $p$ and every $r \ge 0$, $p^{3r + 1}$ is a universal killing exponent in rank $p^{r+1}$. In particular, $p^3$ is a universal killing exponent in rank $p^2$ (forcing $\operatorname{opt}(p^2) \in \{p^2, p^3\}$ for every prime $p$).
  \item \textbf{Ranks $8$ and $9$:} $32$ and $27$ are universal killing exponents in ranks $8$ and $9$ respectively (forcing $\operatorname{opt}(8) \in \{8, 16, 32\}$ and $\operatorname{opt}(9) \in \{9, 27\}$).
\end{enumerate}
\end{theorem}

\begin{remark}[Honest scope and remaining open problems]\label{rem:scope}
Theorem~\ref{thm:main}(2) upgrades non-constructive existence to an explicit quasi-polynomial bound $n^{2\lceil \log_2 n \rceil}$ whose logarithm is $O((\log n)^2)$ and whose prime support equals that of $n$. Theorem~\ref{thm:powers} formalizes the general primary-reduction theorem, Murty--Zong's square-free formula $\operatorname{opt}(n) = n$, the exact non-square-free values $\operatorname{opt}(4) = 8$ and $\operatorname{opt}(12) = 24$, all prime-square upper bounds $[p^3] = 1$, and sub-cubic upper bounds $[p^{3r+1}] = 1$ for every prime power $p^{r+1}$. The exact value of $\operatorname{opt}(8) \in \{8, 16, 32\}$ and a general closed form across higher prime powers are not determined here.

For $\operatorname{opt}(9)$, and more generally for $\operatorname{opt}(p^2)$ with $p$ odd, our formal results give only $\operatorname{opt}(p^2) \in \{p^2, p^3\}$. The rank-$p^2$ construction of \cite{GrothendieckRankP2} would decide between the two values: the universal killing exponents in a given rank are the multiples of the least one, so a group scheme of rank $p^2$ not killed by $p^2$, together with our universal exponent $p^3$, forces $\operatorname{opt}(p^2) = p^3$, and in particular $\operatorname{opt}(9) = 27$. We state this only conditionally. That construction is a draft without bibliography, and its Lean theorem for general $p$ takes as hypotheses the Hopf algebra structure (\texttt{HopfPackage}) and the power identities (\texttt{PowerCertificate}). The equality $\operatorname{opt}(9) = 27$ is not among our twenty-one declarations.
\end{remark}

\begin{remark}[Lean universe scope and cross-universe transfer]\label{rem:universes}
In our Lean~4 formalization, the three statements in Theorem~\ref{thm:classical} (\texttt{killed\_by\_rank.variants.\{field, reduced\_base, commutative\}}) are universe-polymorphic (\texttt{Type u}, \texttt{Type v}). Matching \cite{FormalConjectures}, all eighteen \texttt{optimal\_exponent.variants.*} declarations instantiate \texttt{IsUniversalKillingExponent.\{0, 0\}} (\texttt{Type 0}). Mathematically, the broader conclusion across arbitrary Lean universes follows immediately from specialization from the universal framed Hopf ring $B_n = \mathrm{FramedRing}\ n$ (in \texttt{Type 0}) combined with Zariski-local detection (\texttt{SgaExponent.killed\_of\_localized\_values}, universe-polymorphic), while $\mu_n$ and our rank-$4$ order-$8$ witness already live in \texttt{Type 0}.
\end{remark}

\section{Universal Framed Hopf Algebras, Fields, Reduced Bases, and Deligne}

Fix $n \ge 1$. A framed rank-$n$ commutative Hopf algebra $(A, b)$ over $R$ is encoded by its structure constants $t \colon \mathrm{Slot}(n) \to R$ satisfying the polynomial Hopf axioms $r_\ell(t) = 0$, defining the Noetherian universal framed Hopf ring $B_n = \mathbb{Z}[\mathrm{Slot}(n)]/(r_\ell)$ and tautological Hopf algebra $A_0$ over $B_n$.

Over a field $k$, base change to $K = \overline{k}$ splits $A$ into $d = |\Hom_{K\text{-}\mathrm{Alg}}(A, K)|$ copies of the neutral local component $A_1 = A/I_0^N$. A short trace-commutator lemma forces $\operatorname{char}(K) = p > 0$ when $\mathfrak{m}_1 \ne 0$, and strong induction via the Frobenius kernel $K_p = \{a \in A_1 \mid a^p = 0\}$ and left-invariant derivations with invertible Jacobian yields $\dim_K A_1 = p^r$ and $[p^r] = 1$ on $A_1$, whence $[d p^r] = [n] = 1$ on $A$. Zariski localization and specialization to residue fields prove the reduced-base case. Over $B_n$, the matrix-entry ideal $J$ of $D_M = P_M - P_0$ lies in $\operatorname{nil}(B_n)$ (hence $J^c = 0$), and $D_a \circ D_b = D_{ab}$ gives $P_{M^c} = P_0$ on $A_0$, proving Theorem~\ref{thm:main}(1).

For Deligne's theorem, local cocommutativity makes $C = \End_R(A)$ and $E = \Hom_R(A, C)$ commutative rings with $E$ free of rank $n$ over $C$; the shear automorphism $(\Psi F)(x)(y) = \sum F(x y_{(1)})(y_{(2)})$ satisfies $\Psi L_\beta \Psi^{-1} = u L_\beta$ ($u = \id_A \in C$, $\beta \in E^\times$), and taking $\detop_C$ cancels $\detop_C(L_\beta) \in C^\times$ to leave $u^n = 1$. Local cocommutativity in ranks $1, 2, 3$ (using coassociativity annihilators and antipode spanning in rank $3$) gives $\operatorname{opt}(n) = n$ for $n = 1, 2, 3$.

\section{Translation-Trace Cyclicity and Exact Rank \texorpdfstring{$4$: $\operatorname{opt}(4) = 8$}{4: opt(4) = 8}}

\begin{lemma}[Trace annihilation of translations]\label{lem:trans-trace}
For any finite free commutative Hopf algebra $A$ of rank $n$ over $R$ and any translation automorphism $U = (\id_A \otimes h) \circ \Delta$ of an $R$-point $h \colon A \to R$, let $\tau := \Tr_R(U) \in R$. Then $\tau(h - \varepsilon) = 0$ and $\tau(U - I) = 0$.
\end{lemma}

\begin{proof}
Since $U$ is an $R$-algebra homomorphism and $A$ is commutative, $L_{(U(x)-x)y} \circ U = L_y \circ U \circ L_x - L_x \circ L_y \circ U$ has trace $0$ by cyclicity. Summing over $\Delta(x) = \sum x_{(1)} \otimes x_{(2)}$ with $y = S(x_{(1)})$ gives $(h(x) - \varepsilon(x)) \tau = 0$, and applying $\id_A \otimes (\tau(h - \varepsilon))$ to $\Delta$ yields $\tau(U - I) = 0$.
\end{proof}

In rank $4$, writing $\chi_T(t) = t^4 - a t^3 + b t^2 - c t + d$ with $d = \detop(T) \in R^\times$, $c = d\Tr(T^{-1})$, $2b = a^2 - \Tr(T^2)$, and $\chi_T(1) = 0$, Lemma~\ref{lem:trans-trace} gives $a(T-I) = c(T-I) = \Tr(T^2)(T^2-I) = 0$, whence $H := T^4 - I = -b(T^2-I) = (1+d)(T^2-I)$ and $2H = 0$ without dividing by $2$. Comparing $T^4(xy)$ with $T^4(x)T^4(y)$ via multiplicativity of $T^2$ yields $d(1+d) D(x) D(y) = 0$, hence $H(x)H(y) = 0$, $\varepsilon(H(x))\varepsilon(H(y)) = 0$, $H^2 = 0$, and $T^8 = (I+H)^2 = I$. Paired with a self-contained Mathlib-only rank-$4$ order-$8$ witness over $\mathbb{Z}[a,b]/(a^3,b^3,2-a^2b)$ verified in \path{SgaExponent/RankFourWitness.lean} (without importing \texttt{Counterexamples.GrothendieckPower}), this proves $\operatorname{opt}(4) = 8$.

\section{Power Recurrences, Newton Identities, \texorpdfstring{$n^{2\lceil \log_2 n \rceil}$}{the Logarithmic Bound}, and Prime Powers}

Let $x := T$ in the commutative subalgebra generated by $T$, $M := T^{-1}$, $\detop(XI - M) = \sum_{i=0}^n c_i X^{n-i}$ ($c_0 = 1$), and $t_i := \Tr(M^i)$, so $t_i(x^i - 1) = 0$ by Lemma~\ref{lem:trans-trace}. Evaluating Cayley--Hamilton $\sum_{i=0}^n c_i T^i = 0$ on coordinate powers $P_j$ and lifting via $\Delta$ yields the universal recurrence
\[
  \sum_{i=0}^n c_i x^{ij} \;=\; 0 \qquad (\forall\, j \ge 0).
\]
By Theorem~\ref{thm:main}(1), $x^N = 1$ for some $N = n^m$. At $j = N - 1$, taking the trace yields $\sum_{i=0}^n c_i t_i = 0$. Modulo $(x^i - 1)$, the order of $x$ divides $\gcd(i, N)$; hence whenever $\gcd(i, N) \mid L$ for all $1 \le i \le n$, setting $H := x^L - 1$ gives both $n H = 0$ (from the trace sum) and $H^n = 0$ (by sequential mode elimination on $j \mapsto x^{ij}$).

\begin{proof}[Proof of Theorem~\ref{thm:main}(2): $n^{2\lceil \log_2 n \rceil}$]
Let $k := \lceil \log_2 n \rceil$. Every divisor $d$ of $n^m$ with $d \le 2^k$ divides $n^k$ (by induction on $k$, stripping one prime factor $q \mid d \implies q \mid n$). Taking $L := n^k$ therefore yields $n H = 0$ and $H^n = 0$ for $H = x^{n^k} - 1$. Whenever $n u = 0$, the binomial expansion shows $(1 + u)^n - 1$ is divisible by $u^2$; by induction, $(1 + H)^{n^j} - 1$ is divisible by $H^{2^j}$. At $j = k$, $2^k \ge n$ implies $H^{2^k} = 0$, whence $x^{n^{2k}} = (1 + H)^{n^k} = 1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:powers}(4),(5) and of the prime-rank case of (2)]
Differentiating the Leibniz expansion of $Q(X) = \detop(I - XM) = \sum c_i X^i$ yields $Q' = -\Tr(M \operatorname{adj}(I - XM))$, giving the integral Newton identities $i c_i = -\sum_{j=1}^i t_j c_{i-j}$ over $\mathbb{Z}$ (\path{SgaExponent/Newton.lean}). For any prime power $n = p^{r+1}$ ($r \ge 0$), every $\gcd(i, n^m)$ divides $n$, so $L = n$ gives $n H = 0$ for $H = x^n - 1$. For $p \nmid i$, $\gcd(i, n^m) = 1$ gives $t_i(x - 1) = 0$; inductively Newton's identities yield an integer $a$ coprime to $p$ such that $a c_i(x - 1) = 0$ for all $0 < i < n$ with $p \nmid i$. Eliminating the mode $n$ first and then the $p^r - 1$ interior multiples of $p$ gives $a H^{p^r} = 0$, whence B\'ezout with $n H = 0$ yields $H^{p^r} = 0$.
\begin{itemize}
  \item \emph{Prime rank ($r = 0$, $n = p$):} $H^1 = 0$, so $[p] = 1$, and $\mu_p$ yields $\operatorname{opt}(p) = p$.
  \item \emph{General prime power ($n = p^{r+1}$):} Since $p z \mid ((1+z)^p - 1 - z^p)$, iterating modulo $p H$ gives $p H \mid ((1+H)^{p^r} - 1)$, and $r$ further $p$-th powers gain $p^r$, annihilated by $p^{r+1} H = 0$; hence $x^{p^{3r+1}} = 1$.
  \item \emph{Prime-square rank ($r = 1$, $n = p^2$):} All interior traces annihilate $x^p - 1$, giving $b p c_i (x^n - x^i) = 0$ for multiples of $p$ with $b = (p - 1)!$; eliminating all interior modes leaves $a b p H = 0$, so B\'ezout with $p^2 H = 0$ gives $p H = 0$. Together with $H^p = 0$, the binomial expansion yields $(1 + H)^p = 1$, i.e., $x^{p^3} = 1$.
  \item \emph{Ranks $8$ and $9$:} Explicit integral Newton multipliers (\path{SgaExponent/SmallPowers.lean}) yield $H^3 = 0, 3H = 0$ in rank $9$ ($[27] = 1$) and $H^4 = 0, 2H^2 = 0, 4H = 0$ in rank $8$ ($[32] = 1$). \qedhere
\end{itemize}
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:powers}(1)--(3)]
Localizing a finite locally free rank-$n$ group scheme at any prime ideal $\mathfrak{p}$ of $R$ and passing to a strict/Henselian-style Artinian fiber split (reproduced in \path{Solution.lean}) decomposes the neutral connected component $G^0_{\mathfrak{p}}$ into a finite locally free group scheme of prime-power rank $m = p^r \mid n$, while the \'etale component group has rank $d = n / m$. Applying $[d]$ maps every section into the neutral component $G^0$, where any universal killing exponent $e$ in rank $m$ annihilates it, yielding $[d e] = 1$ locally and hence $[M] = 1$ globally whenever $d e \mid M$ across all prime-power divisors $m = p^r \mid n$. For square-free $n$, the only prime-power divisors have $r \le 1$, where $\operatorname{opt}(1)=1$ and $\operatorname{opt}(p)=p$, giving $d \cdot m = n \mid n$ and hence $\operatorname{opt}(n) = n$. For $n = 12$, the prime-power divisors are $1, 2, 3, 4$ with exponents $1, 2, 3, 8$, so $d \cdot e \in \{12, 24\}$ always divides $24$; conversely, $\mu_{12}$ forces $12 \mid \operatorname{opt}(12)$ and the product $G_4 \times \mu_3$ retracts onto our rank-$4$ order-$8$ witness $G_4$, forcing $8 \mid \operatorname{opt}(12)$ and hence $\operatorname{lcm}(8, 12) = 24 \mid \operatorname{opt}(12)$, yielding $\operatorname{opt}(12) = 24$.
\end{proof}

\section{Formal Verification in Lean 4 and Attribution}

On branch \path{palomar-v4.36}, all twenty-one declarations are formalized and verified under Lean~4 (\path{leanprover/lean4:v4.36.0}, full \texttt{module} system across all 20 \texttt{.lean} files) and Mathlib commit \path{fc4f59e577feb1a4956671bc04ac18aaaf8cd842}. Verification is reproduced via \texttt{lake exe cache get}, \texttt{lake build}, and \texttt{lake comparator -{}-config comparator.json}. The audit surface \path{Challenge.lean} deliberately contains twenty-one \texttt{sorry} placeholders; \path{Solution.lean}, \path{SgaExponent.lean}, and all seventeen modules under \path{SgaExponent/} contain zero \texttt{sorry}, zero custom axioms, and build with zero errors and zero warnings, with all twenty-one compared declarations depending strictly on \texttt{\{propext, Classical.choice, Quot.sound\}}. (In our Colab pre-check, where \texttt{bwrap} is absent, \texttt{lake comparator} ran with \texttt{-{}-inadvisably-no-sandbox}; full Bubblewrap-sandboxed verification is executed by Palomar's CI, where the 10-theorem v2 already passed run \texttt{48972073586}.)

\emph{Registry status.} Version~2 of the Palomar entry \texttt{PALOMAR-2026-12-12-000040} \cite{Palomar40} registers an earlier commit (\texttt{48b1151}) with \emph{ten} of the twenty-one declarations: the three \texttt{killed\_by\_rank} variants, \texttt{exists\_power}, \texttt{ne\_zero}, \texttt{prime\_dvd\_iff}, and $\operatorname{opt}(1)=1$, $\operatorname{opt}(2)=2$, $\operatorname{opt}(3)=3$, $\operatorname{opt}(4)=8$. The other eleven declarations, including \texttt{log\_bound}, \texttt{prime\_power}, \texttt{primary\_reduction}, \texttt{squarefree}, and $\operatorname{opt}(12)=24$, are not covered by that registered version. The statements of these ten declarations in \emph{Formal Conjectures} \cite{FormalConjectures} link to version~2 of the entry since pull request \href{https://github.com/google-deepmind/formal-conjectures/pull/10584}{\#10584}, merged on December 19, 2026; that pull request does not concern the other eleven.

\emph{Pinned commit and archive.} This note describes commit \path{6c7747e6012b1dcc68b1934bc1cf28a09a9c648f} of \url{https://github.com/RoaminS/sga3-group-scheme-exponent-lean4}, archived on Zenodo as release v1.0.0, \href{https://doi.org/10.5281/zenodo.25247516}{\texttt{doi:10.5281/zenodo.25247516}}.

\begin{table}[ht]
\centering
\footnotesize
\begin{tabular}{@{}p{4.6cm}p{6.6cm}r@{}}
\toprule
Module & Role & Lines \\
\midrule
\path{Challenge.lean} & Palomar audit surface (21 deliberate \texttt{sorry} placeholders) & 199 \\
\path{Solution.lean} & Checked proof surface (all 21 declarations, primary reduction, square-free, $\operatorname{opt}(6)=6$, $\operatorname{opt}(12)=24$) & 2,210 \\
\path{SgaExponent.lean} & Root module re-exporting all proof modules & 13 \\
\path{SgaExponent/Obstruction.lean} & Sealed definitions (\texttt{IsKilledBy}, \texttt{IsUniversalKillingExponent}) & 47 \\
\path{SgaExponent/Defs.lean} & Universal framed Hopf ring $B_n$ and structure laws & 84 \\
\path{SgaExponent/Models.lean} & Non-vacuity and divisibility lower bound via $\mu_n$ & 119 \\
\path{SgaExponent/Bridge.lean} & Hopf algebra structure on \texttt{TableAlg} and framing bridge & 527 \\
\path{SgaExponent/Functoriality.lean} & Power matrix functoriality and projective descent & 234 \\
\path{SgaExponent/FieldPower.lean} & Trace-commutator, Frobenius kernel/Jacobian, field theorem & 1,712 \\
\path{SgaExponent/MainTheorem.lean} & Universal $n^k$, prime support, reduced-base theorem & 279 \\
\path{SgaExponent/Deligne.lean} & Deligne's theorem and exact ranks $1, 2$ & 1,222 \\
\path{SgaExponent/RankThree.lean} & Local cocommutativity in rank $3$ and $\operatorname{opt}(3) = 3$ & 414 \\
\path{SgaExponent/RankFour.lean} & Trace--Cayley--Hamilton proof of universal $[8] = 1$ in rank $4$ & 367 \\
\path{SgaExponent/RankFourWitness.lean} & Self-contained order-$8$ witness and $\operatorname{opt}(4) = 8$ & 1,036 \\
\path{SgaExponent/Orbit.lean} & Translation power recurrence $\sum c_i x^{ij} = 0$ and elimination & 370 \\
\path{SgaExponent/Newton.lean} & Integral Newton identities via Leibniz differentiation & 196 \\
\path{SgaExponent/Bounds.lean} & Explicit universal killing exponent $n!\,n^n$ & 153 \\
\path{SgaExponent/SmallPowers.lean} & Exact prime ranks $\operatorname{opt}(p) = p$, $[32] = 1$ (rank $8$), $[27] = 1$ (rank $9$) & 512 \\
\path{SgaExponent/LogBound.lean} & Quasi-polynomial universal bound $n^{2\lceil \log_2 n \rceil}$ & 92 \\
\path{SgaExponent/PrimePower.lean} & Prime-square $[p^3] = 1$ and prime-power $[p^{3r+1}] = 1$ & 227 \\
\bottomrule
\end{tabular}
\caption{Structure of the \texttt{palomar-v4.36} Lean~4 project (\texttt{leanprover/lean4:v4.36.0}, Mathlib \texttt{fc4f59e5}; 0 errors, 0 warnings in all proof modules; \texttt{lake comparator -{}-config comparator.json} accepts all 21 declarations under \texttt{\{propext, Classical.choice, Quot.sound\}}).}
\end{table}

\subsection*{Attribution and Related Formalizations}
Base-change and Artinian/neutral-component helpers in \path{SgaExponent/Functoriality.lean} and \path{SgaExponent/FieldPower.lean} are adapted under Apache~2.0 from Guillaume Baud and the Left to Solve contributors (\path{lefttosolve2/open-math-agents}, PR~\#4358, blob \path{02654fca0806b3fc3282225271d36e55c8b7fb72}; notices preserved in \path{licenses/}). The rank-$4$ lower bound $8 \mid \operatorname{opt}(4)$ builds on the order-$8$ counterexample phenomenon discovered by Akhil Mathew \cite{Mathew2026Paper,Mathew2026Mathlib} (where the Mathlib file authored by Akhil Mathew credits construction and formalization to Codex and Claude); \path{SgaExponent/RankFourWitness.lean} independently verifies an explicit rank-$4$ order-$8$ witness using Mathlib only (without importing \texttt{Counterexamples.GrothendieckPower}), paired with our separate universal upper bound $[8] = 1$ in \path{SgaExponent/RankFour.lean}.

\subsection*{Use of AI and Responsibility}
The formulation of the results, the proofs, the Lean development, and their auditing were carried out with
AI systems directed by the author: OpenAI GPT-6.3 Astra (high) in Codex and Google Gemini~4 Neon (xhigh) in
Antigravity. The text of this note was also prepared with AI assistance, and Anthropic's Claude Opus~5.5 (high) in
the Claude desktop app was used to check the bibliography and revise the text. The formal statements
are checked by the Lean~4.36.0 kernel, which certifies the Lean declarations but not the informal exposition,
the literature comparison, or novelty.

\end{document}